\documentclass[11pt,reqno]{amsart}
\usepackage[paperwidth=7.5in,paperheight=10.5in,
  textwidth=5.75in,textheight=8.23in,headheight=14pt,headsep=15pt,
  top=1.14in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={When quiver flag zeta functions miss homology: five subspaces, a unique exceptional polytope, and an eight-query threshold},
 pdfauthor={Kevin Cui},pdflang={en},
 pdfsubject={Subspace configurations, quiver flags and intersection complexes},
 pdfkeywords={subspace arrangement, Newton polytope, quiver flag, zeta function, homology, finite field, query complexity}}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}
\newcommand{\1}{\mathbf 1}
\newcommand{\st}{\operatorname{st}}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\Rk}{\operatorname{rank}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\PP}{\mathbb P}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\acite}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\makeatletter
\renewcommand{\@settitle}{%
  \begingroup\centering\LARGE\bfseries
  \baselineskip=22pt\relax\@title\par\endgroup}
\makeatother
\title[Quiver flag zeta functions and five-subspace homology]{When quiver flag zeta functions miss homology:\\
  five subspaces, a unique exceptional polytope,\\
  and an eight-query threshold}
\author{Kevin Cui}
\date{}
\begin{document}
\begin{abstract}
Can two configurations of linear subspaces share the same star-quiver
Newton polytope---and even the same quiver flag zeta functions over
every finite extension---yet have different intersection-complex
homology? Never for at most four subspaces in any ambient dimension.
For five subspaces in dimension five, ambiguity is confined to a single
exceptional polytope---occurring over every field of size greater than
two and never over \(\mathbb F_2\)---and over \(\mathbb F_q\) identical
ranks of all sums of pairwise intersections together with identical
quiver flag zeta functions across all finite extensions \(\mathbb F_{q^m}\)
coexist with distinct Betti numbers if and only if \(q\geq 5\). On the
\(h\)-fold dilate of this exceptional polytope, a single triple
intersection of explicit sums recovers the missing Betti number
\(d\in\{0,\ldots,h\}\) from eight suitably chosen embedded pairwise
intersections, whereas any randomized adaptive algorithm making seven
queries over \(\mathbb F_q\) has worst-case success probability at most
\(1/(h+1)+Cq^{-\gamma h}\) for absolute constants \(C,\gamma>0\),
matching uniform guessing up to an exponentially small error. The proofs
combine an exterior-algebra formula for top cycles, an exact transversal
compression of complete flag multisets (resolving \(q=8\) via a
projective equivalence of plane cubics), and a uniform finite-field
decoupling lemma for random matrices; all finite-field and polynomial
certificates are verified by three bundled exact-arithmetic Python
scripts.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How much numerical data about a labelled configuration of subspaces
determines the homology of its intersection complex? For at most four
subspaces in any ambient dimension, the Newton polytope of the
associated star-quiver representation always suffices. For five
subspaces in dimension five, a single exceptional polytope breaks
determination over every field with more than two elements---and over
\(\F_q\) the missing Betti number can remain invisible even to all ranks
of sums of pairwise intersections and all quiver flag zeta functions
across every finite extension \(\F_{q^m}\) precisely when \(q\ge 5\).
On the \(h\)-fold dilate of this exceptional polytope, recovery exhibits
an equally sharp threshold: eight suitably chosen embedded pairwise
intersections always determine the homology via one triple intersection
of explicit sums, while seven adaptive randomized queries over \(\F_q\)
cannot beat blind guessing \(1/(h+1)\) by more than \(Cq^{-\gamma h}\)
for absolute constants \(C,\gamma>0\).

To state these results precisely, let \(U=(U_1,\ldots,U_n)\) be subspaces of a finite-dimensional vector
space \(V\) over a field \(k\). Labels matter throughout. To each test
subspace \(K\leq V\) attach the vector
\[
       \big(\dim K,\ \dim(K\cap U_1),\ldots,\dim(K\cap U_n)\big).
\]
One way to use these data is to vary the relative value of the
intersections and the cost of the test space. This gives the
\emph{weighted intersection profile}
\begin{equation}\label{eq:profile}
 F_U(a,c)=\max_{K\le V}
 \left\{\sum_{i=1}^n a_i\dim(K\cap U_i)-c\dim K\right\},
 \qquad a\in\R_{\ge0}^n,\quad c\in\R .
\end{equation}
For each \(a\), take the upper concave envelope of the maximum weighted
dimension at each integer \(\dim K\). If its slopes on the unit
intervals are \(\lambda_j(a)\), then
\(F_U(a,c)=\sum_j(\lambda_j(a)-c)_+\), where \(x_+=\max(x,0)\).
The one-sided derivatives in \(c\) recover the slopes with multiplicity.

The same input defines a chain complex. For \(\varnothing\ne S\subseteq
[n]=\{1,\ldots,n\}\), put \(I_S=\bigcap_{i\in S}U_i\) and \(L_{ij}=I_{\{i,j\}}\).
We use the augmented complex
\begin{equation}\label{eq:complex}
 C_p(U)=\bigoplus_{|S|=p+1} I_S\quad(p\ge0),\qquad
 C_{-1}(U)=\sum_i U_i .
\end{equation}
The differential is the alternating sum of inclusions obtained by
deleting an index in increasing order. The augmentation is addition.
Write \(\beta_p(U)=\dim H_p(C_\bullet(U))\). In particular, \(\beta_0\)
counts relations among the members modulo those obtained by transferring
a vector between two members along their intersection.

Already the weights supported on subsets recover the dimensions of
all the terms of \eqref{eq:complex}. The issue is whether varying the
weights also determines the ranks of its differentials. The first
obstruction occurs for five members. Its geometry is as follows.

\begin{defn}\label{def:star}
A configuration of five subspaces satisfies the \emph{star
condition of size \(h\)} if \(h\ge1\),
\[
 \dim V=5h,\qquad \dim U_i=3h,\qquad \dim L_{ij}=h\quad(i\ne j)
\]
and, for each \(i\), any three of the four incident spaces \(L_{ij}\)
sum directly to \(U_i\). We call the pairs \(ij\) edges and denote the
set of edges by \(\cE\). The four edges incident to \(i\) form its star.
\end{defn}

For five subspaces take the two horizontal edges, the two vertical
edges and the four sides of the square in the following diagram.
\begin{equation}\label{eq:readout}
\vcenter{\hbox{\setlength{\unitlength}{1pt}%
\begin{picture}(100,90)(-50,-45)
 \thinlines
 \put(-32,0){\line(1,1){32}}\put(-32,0){\line(1,-1){32}}
 \put(0,32){\line(1,-1){32}}\put(0,-32){\line(1,1){32}}
 \thicklines
 \put(-32,0){\line(1,0){64}}\put(0,-32){\line(0,1){64}}
 \put(0,0){\circle*{4}}\put(-32,0){\circle*{4}}\put(32,0){\circle*{4}}
 \put(0,32){\circle*{4}}\put(0,-32){\circle*{4}}
 \small
 \put(6,6){\makebox(0,0){$1$}}\put(-40,0){\makebox(0,0){$2$}}
 \put(0,40){\makebox(0,0){$3$}}\put(40,0){\makebox(0,0){$4$}}
 \put(0,-40){\makebox(0,0){$5$}}
 \put(-16,6){\makebox(0,0){$\scriptstyle X$}}
 \put(6,-16){\makebox(0,0){$\scriptstyle Y$}}
 \put(21,21){\makebox(0,0){$\scriptstyle Z$}}
\end{picture}}}
\qquad
\begin{aligned}
 X&=L_{12}+L_{14},\\
 Y&=L_{13}+L_{15},\\
 Z&=L_{23}+L_{25}+L_{34}+L_{45},\\
 d(U)&=\dim(X\cap Y\cap Z).
\end{aligned}
\end{equation}

\begin{mainthm}[Determination and recovery]\label{thm:main}
For \(n\le4\), the profile determines every \(\beta_p\) in every
ambient dimension. For \(n=\dim V=5\), the only profile that can admit different
Betti numbers is the common profile of the configurations satisfying
the star condition of size one. It admits both exact and nonexact complexes
over every field with more than two elements. Over \(\F_2\) there is no
ambiguity.

More generally, for each \(h\), the star condition of size \(h\)
characterizes the full fibre of a single profile \(hF_*\), where \(F_*\)
is given in \eqref{eq:poly}. On that fibre
\[
   \beta_0=\beta_1=d(U)\in\{0,\ldots,h\},\qquad \beta_p=0\quad(p\ge2).
\]
Except when \(k=\F_2\) and \(h=1\), every displayed value occurs.
\end{mainthm}

Thus for five members in dimension five, the profile and the one bit
\([X\cap Y\cap Z\ne0]\) suffice for every input. In the ambiguous case
the extra measurement itself is a weighted profile evaluation, namely
\(F_{(X,Y,Z)}((1,1,1),2)\). Padding the ambient space by a direct
complement preserves homology and introduces no ambiguity into the
profile. In particular five is the least ambient dimension for
failure with five members over any field of size greater than two.

How much of the geometry can one retain without detecting this bit?
Over a finite field record the whole array
\((\dim(K_j\cap U_i))_{j,i}\) for each complete flag \((K_j)\) in \(V\).
Let \(\cF_U\) be the multiset of these arrays. The flags themselves
carry no labels, while the columns of every array do. Also record
\begin{equation}\label{eq:edgerank}
      r_U(S)=\dim\sum_{e\in S} L_e\qquad (S\subseteq\cE).
\end{equation}

\begin{mainthm}[Flags over extensions]\label{thm:flags}
Over \(\F_q\), there exist two labelled five-member configurations
in dimension five with different Betti numbers, identical \(r_U\),
and identical \(\cF_U\) after scalar extension to every
\(\F_{q^m}\), \(m\ge1\), if and only if \(q\ge5\). The examples have
isomorphic labelled restrictions to every proper subset. One complex
is exact and the other has \(\beta_0=\beta_1=1\).
\end{mainthm}

We give a one-parameter family in characteristic at least five. A
change of one member which preserves every common transversal handles
most of the remaining fields. The order-eight case uses a projective
equivalence of two plane cubics. The small finite checks in the proof
are specified in Appendix~\ref{sec:small}.

We finally allow access to the \emph{embedded} \(L_e\). The algorithm
knows \(k,V,h\) and the profile \(hF_*\). Each query names one edge and
returns its entire subspace in the given coordinates on \(V\).
The goal is to recover the integer \(d(U)\).

\begin{mainthm}[Edge queries]\label{thm:queries}
Eight queries suffice. With the sole exception \(k=\F_2,\ h=1\),
eight are necessary in the worst case even with adaptive, error-free
queries. For \(k=\F_q\), let \(s_7(q,h)\) be the supremum over randomized
adaptive algorithms using at most seven queries of the minimum, over
inputs, of the probability of a correct answer. For absolute constants
\(C,\gamma>0\),
\begin{equation}\label{eq:minimax}
  \frac1{h+1}\ \le\ s_7(q,h)\ \le\ \frac1{h+1}+Cq^{-\gamma h}.
\end{equation}
\end{mainthm}

The source of the gap is that eight suitably chosen edges span all
five members. Any seven leave two unobserved edges with a common
endpoint. We count completions across all \(h+1\) homology dimensions,
including the two extreme ones. This uniformity is essential for the
worst-case bound.

\subsection{Relation to earlier work}
Regard \(U\) as the representation \(M_U\) of the star quiver with
arrows \(i\to0\), with \(V\) at \(0\) and the inclusions at the arrows.
The Newton polytope \(\cN(M_U)\) is the convex hull of the dimension
vectors of its subrepresentations. Its support function at
\((-c,a_1,\ldots,a_n)\) equals \(F_U(a^+,c)\), where \(a_i^+=\max(a_i,0)\).
Indeed, after fixing the subspace \(K\) at \(0\), the space at \(i\)
may be any subspace of \(K\cap U_i\). Thus the profile and the Newton
polytope determine each other. On integral weights this is the tropical \(F\)-polynomial of
Fei~\cite[Definition 3.1]{Fei}, with subrepresentations taken over
the given field. Fei's Theorem~3.6 relates its values to Hom
dimensions for general presentations after scaling the weight.
Our cycle equations instead single out specific sources in
\eqref{eq:maps}. Weighted intersection
dimensions also occur in the numerical stability criterion of
Hu~\cite[Theorem 2.2]{Hu} and in the subspace optimization problem for
linear requests in~\cite{Cui}.

The complex \eqref{eq:complex} is the intersection complex of a
family in a subspace lattice, with its sum as augmentation. Its
relation to distributivity goes back to Zharinov~\cite{Zharinov}.
See also Maszczyk~\cite[Section 1]{Maszczyk}. We ask about the homology
of a given labelled family, without assuming that its generated
lattice is distributive. A second description uses the derived matroid
of Oxley and Wang~\cite{OW}. In the size-one case the four lines at a
vertex form a circuit. The first Betti number counts dependencies
among the five circuit vectors of the stars
(Proposition~\ref{prop:derived}). Theorem~2.6 of~\cite{OW} already
shows that the derived matroid can depend on the representation over
every field other than \(\F_2,\F_3\). Our restrictions fix a prescribed
set of five circuits, the Newton polytope and all the flag counts
in Theorem~\ref{thm:flags}.

There is a useful exact interpretation of the flag condition. A quiver
flag here is a chain of subrepresentations with prescribed dimension
vectors, with equality at individual vertices allowed.

\begin{prop}\label{prop:qflags}
For fixed dimensions over a finite field, \(\cF_U\) and the numbers of
quiver flags of all dimension sequences determine each other.
In particular the examples of Theorem~\ref{thm:flags} have quiver flag
varieties with the same zeta functions for every dimension sequence.
\end{prop}

\begin{proof}
Fix a central flag \(K_1\le\cdots\le K_\ell\) and put
\(a_{ij}=\dim(U_i\cap K_j)\). For prescribed dimensions \(t_{ij}\)
at the other vertices, the number of lifts is
\[
     \prod_i\prod_{j=1}^{\ell}
      \genfrac{[}{]}{0pt}{}{a_{ij}-t_{i,j-1}}{t_{ij}-t_{i,j-1}}_q,\qquad t_{i,0}=0,
\]
with zero for inadmissible entries. Here \(\genfrac{[}{]}{0pt}{}{r}{s}_q\) counts
the \(s\)-planes in \(\F_q^r\). The formula follows by lifting in
increasing order of \(j\). Partial central flags have a constant
number of full refinements for fixed dimensions. Repeated central
spaces simply repeat a column of the data \(a\).
Conversely, restrict to complete central flags and allow \(t\) to run
over all possible array shapes \(a\), meaning all nondecreasing rows
with the given dimension bounds and allowed increments. The coefficient
is zero unless \(t\le a\) entrywise and is one on the diagonal. Triangular
inversion recovers the multiplicities. Point counts over all finite
extensions determine the zeta function by definition.
\end{proof}

\section{Cycles detected by the profile}\label{sec:cycles}

Write \(c_p=\dim C_p(U)\), \(z_p=\dim\ker\partial_p\).
For every nonempty \(S\), with \(\1_S\) its indicator, one has
\begin{equation}\label{eq:pure}
 \dim I_S=F_U(\1_S,|S|-1),\qquad
 \dim\sum_{i\in S}U_i=\sum_{i\in S}\dim U_i-F_U(\1_S,1).
\end{equation}
The first identity follows by subadditivity of codimension in \(K\).
The second follows by including the kernel of addition on the
\(K\cap U_i\) into the kernel on the \(U_i\). Equality is attained at
the intersection and at the sum, respectively. In particular \(c_p\)
and \(z_0=c_0-c_{-1}\) are known. We will use
\begin{equation}\label{eq:betti}
                   \beta_p=z_p+z_{p+1}-c_{p+1}.
\end{equation}

We can also read the profile of \(B=(L_{ij})_{j\ne i}\) inside \(U_i\).
If \(a_i=0\), \(c\ge0\) and \(M>\sum_j a_j\), then
\begin{equation}\label{eq:restrict}
     F_B((a_j)_{j\ne i},c)=F_U(a+M e_i,M+c).
\end{equation}
Replacing \(K\) on the right by \(K\cap U_i\) preserves the term at
\(i\) and saves more per lost dimension than the remaining terms can
lose. Negative penalties on the left are handled by taking \(U_i\).
Thus all dimensions of sums of incident edge spaces are known. Profiles
of subfamilies are obtained by setting the other weights to zero.

\begin{lemma}\label{lem:top}
For \(n\ge3\) one has
\[
 z_{n-1}=0,\qquad z_{n-2}=c_{n-1},\qquad
 z_{n-3}=F_U((n-2)\1,n^2-3n+1).
\]
\end{lemma}

\begin{proof}
The top differential is injective. In degree \(n-2\), the cycle
equations identify the components indexed by the omitted vertices,
up to their alternating signs, with a single vector in \(I_{[n]}\).

For the third assertion set \(E=k^n/k\1\) and let \(\bar e_i\) be the
images of the coordinate vectors. In any degree \(p\ge0\), cycles are
the linear maps
\begin{equation}\label{eq:maps}
 f:\bigwedge^{p+1} E\longrightarrow V,\quad
 f\left(\bar e_i\wedge\bigwedge^p E\right)\subseteq U_i\quad(1\le i\le n).
\end{equation}
Indeed, a chain gives a map out of \(\bigwedge^{p+1}k^n\) by its values
on the standard wedges. The cycle equations say precisely that it
vanishes on \(\1\wedge\bigwedge^p k^n\), including the augmentation
when \(p=0\).

For \(p=n-3\), a volume form identifies the source with
\(H=E^*=\{x\in k^n:\sum_i x_i=0\}\) and the distinguished subspaces
with \(H_i=H\cap\{x_i=0\}\). Consider, for \(K\le V\), the restriction map
\[
  \rho_K:\Hom(H,K)\longrightarrow
        \bigoplus_i\Hom(H_i,K/(K\cap U_i)).
\]
Its kernel lies in the space of cycles. The source dimension minus the
target dimension is
\((n-2)\sum_i\dim(K\cap U_i)-(n^2-3n+1)\dim K\).

Choose \(K\) to be the sum of the images of all allowed maps. Then the
kernel is the whole cycle space and \(\rho_K\) is surjective. To see
surjectivity, first use the model target \((H,H_i)\). Endomorphisms
preserving all \(H_i\) are scalar, since the \(n\) coordinate forms
on \(H\) have a unique relation up to scale and all its coefficients
are nonzero. The dimension difference is one, so the model map is
onto. Now take a basis \(f_j\) of allowed maps. The surjection
\(\bigoplus_j H\to K\) given by the \(f_j\) induces surjections
\(\bigoplus_j H/H_i\to K/(K\cap U_i)\). Lift each target map through
these, use the model surjectivity on each copy, and compose with the
\(f_j\). This proves the assertion, also when \(K=0\).
\end{proof}

For \(n\le2\) the complex is exact. For \(n=3,4\), Lemma~\ref{lem:top}
and \eqref{eq:betti} prove determination. For \(n=5\), only \(z_1\)
remains unknown. Formula~\eqref{eq:maps} presents it as
\(\dim\Hom(W,M_U)\) for the fixed quiver representation \(W\) with
central space \(\bigwedge^2 E\) and leaves \(\bar e_i\wedge E\).
For five three-planes in dimension five the map defining this Hom space
is square of size \(30\), from \(\Hom(\bigwedge^2E,V)\) to
\(\bigoplus_i\Hom(\bar e_i\wedge E,V/U_i)\). This is a determinantal
test of the type studied in quiver invariant theory~\cite{SVdB}.
On the examples of Theorem~\ref{thm:flags} its nullity will be zero
or one even though all the flag counts agree.

\begin{remark}\label{rem:four}
A general Hom dimension can vary already for four members. In \(k^2\)
take the ordered lines of slopes \(0,\infty,1,\lambda\), with
\(\lambda\notin\{0,1\}\). For two distinct choices of \(\lambda\),
the profiles agree, and over a finite field the flag multisets agree
over every extension. A central linear map preserving the first three
lines must be scalar. Thus the endomorphism space has dimension one
but the Hom space between the two configurations has dimension zero.
Lemma~\ref{lem:top} explains why such a change cannot affect the
homology of four members.
\end{remark}

\section{The exceptional profile}\label{sec:exceptional}

\subsection{Reduction to four vertices}
Suppose for now that \(n=\dim V=5\). Put
\(g(U)=c_0-\Rk\partial_1\). This is the dimension of the space of
tuples of linear forms on the \(U_i\) which agree on each common
intersection. We call such tuples compatible. Determining \(g\)
is equivalent to determining \(z_1\). If we delete one member,
the value of \(g\) for the remaining family is known by
Section~\ref{sec:cycles}.
If \(U_i\) is contained in another member, the form on \(U_i\) is
forced and always extends the tuple. If its contacts \(L_{ij}\) are
all zero, it contributes \(\dim U_i\) free parameters. These rules
treat in particular dimensions zero, one and five.

Fix a member \(U_a\) and set \(Q=V/U_a\). For \(i,j\ne a\)
let \(B_{ij}\) be the image of \(L_{ij}\) in \(Q\). Index the basis
of \(k^4\) by the four labels other than \(a\). Then
\begin{equation}\label{eq:anchor}
 \Rk\partial_1=\sum_{i\ne a}\dim L_{ia}
   +\dim\left(\sum_{\substack{i<j\\i,j\ne a}} (e_i-e_j)\otimes B_{ij}\right).
\end{equation}
Indeed, quotient the image by the columns incident to \(a\).
Projecting the four other rows to \(Q\) realizes this quotient
faithfully. Any element in the kernel can be cleared in each of
those rows by the incident columns, and its total sum is zero.
All dimensions of sums of the \(B_{ij}\) at a common vertex \(i\)
are known, since
\[
  \dim\sum_{j\in J} B_{ij}
      =\dim\left(L_{ia}+\sum_{j\in J} L_{ij}\right)-\dim L_{ia}
\]
by containment in \(U_i\). Use \eqref{eq:restrict} and \eqref{eq:pure}.
For a hyperplane anchor the second term of \eqref{eq:anchor} is just
the incidence rank of the graph of nonzero \(B_{ij}\), hence known
by taking a forest in each component. We are left with two- and
three-dimensional members, with no containments.

\begin{lemma}\label{lem:planar}
If all five remaining members are two-planes, the profile determines \(g\).
\end{lemma}
\begin{proof}
A plane meeting the others in at most two distinct nonzero lines
can be deleted. Compatible forms on the others prescribe consistent
values on these lines and extend to the plane with \(2-r\) free
parameters for \(r\) distinct lines. Equality of contact lines is
known from triple intersections. Assume each plane has at least
three distinct contacts.

There must be a triple of planes with three distinct pairwise
intersections. If a line is shared by at least three planes, it must
be shared by exactly three, and both other planes must meet all
three away from the shared line. Either other plane with two of
the three gives such a triple. Otherwise the intersection graph
has minimum degree at least three on five vertices. The endpoints
of any edge have a common neighbour.

The triple lies in a three-space \(H\), the sum of its first two
members. A plane outside \(H\) could have just one contact from
inside \(H\) and at most one other, so all planes lie in \(H\).
A compatible tuple is the restriction of a single form on \(H\).
The first two determine it and every other plane meets the triple
along at least two distinct lines. Thus \(g=3\).
\end{proof}

\begin{lemma}\label{lem:quotient}
For a three-plane anchor, the profile determines \(g\) unless all
six \(B_{ij}\) are lines, with the three at each vertex distinct.
\end{lemma}
\begin{proof}
Here \(\dim Q=2\). We know which adjacent lines coincide.
First contract all edges carrying \(Q\). In a component of \(s\)
vertices they contribute \(2(s-1)\) to the rank in \eqref{eq:anchor},
and the quotient adds the rows of that component together. Between
each resulting pair take the sum of the parallel edge spaces.

Suppose there is exactly one nonsingleton component. The remaining
graph has at most three vertices. Each merged space can be read
at its singleton endpoint. In a triangle the rank is the sum of
the three dimensions minus the dimension of the common intersection,
since a relation must use the same vector around the triangle with
consistent signs. The edge between singletons has dimension at most
one, so the common dimension is read at the singletons.

If there are two nonsingleton components, both are pairs. Only the
span of the cross edges is needed. Two distinct adjacent lines span
\(Q\), and an equality of directions propagates along a connected edge
set. The sole undecided case is a matching of two nonzero cross edges.
All four vertices then correspond to three-planes meeting \(U_a\) in
a line, since each projects onto \(Q\) and contains the nonzero
intersection with \(U_a\) forced by dimension. The two other cross
edges have zero projection. Each represents a nonzero intersection
inside \(U_a\), identifying two of these lines. Thus \(U_a\) has at
most two distinct contacts. A compatible tuple after deletion extends
with \(3-\dim\sum_{i\ne a} L_{ia}\) free parameters.

Finally assume that no edge carries \(Q\). If some vertex has at
most two distinct nonzero directions, eliminate its row. Each
direction contributes one to the rank. For each group of equal
directions the remaining columns are the edges of a tree joining
the other endpoints in that direction, as is seen by subtracting a
fixed column in the group. At both new endpoints the direction was
already present. Thus on the remaining triangle we know all merged
dimensions and all comparisons of incident lines. These determine
the common intersection, proving the lemma.
\end{proof}

If the profile fails to determine homology, every three-plane must
pass the exceptional test of Lemma~\ref{lem:quotient}. Two three-planes
cannot meet in a plane, for after quotienting by one the other would
have only a one-dimensional image. Any two-plane would have to
project onto the quotient for \emph{every} three-plane anchor and
so would meet each of them trivially. If there were two anchors, a
zero projected edge would result. If there were only one, it would
have no contacts. Both possibilities have been excluded. We conclude
that all members are three-planes, their pairwise intersections are
lines and no triple has nonzero intersection. Quotienting by any
one neighbour shows that the images of the other three contact lines
at a vertex are pairwise distinct. This is precisely the size-one
star condition.

\subsection{The profile in every size}
Order the weights so that \(a_1\ge\cdots\ge a_5\), and set \(A=\sum a_i\).
Define
\begin{equation}\label{eq:poly}
\begin{split}
 F_*(a,c)=\max\{&0,\ a_1+a_2-c,\ 2a_1+a_2+a_3-2c,\\
                &A+2a_1-3c,\ A+a_1+a_2+a_3-3c,\ 3A-5c\}.
\end{split}
\end{equation}

\begin{prop}\label{prop:star}
The equation \(F_U=hF_*\) is equivalent to the star condition of
size \(h\).
\end{prop}
\begin{proof}
The dimensions of \(V\), the members and their pairwise intersections
follow from the profile at zero weights and negative penalty, and
from \eqref{eq:pure}. For four distinct labels \(i,j,l,m\),
\[
           F_*(2e_i+e_j+e_l+e_m,3)=0 .
\]
Testing on \(K=L_{ij}+L_{il}+L_{im}\) therefore gives
\(3h\le\dim K\), proving the star condition.

Conversely, suppose the condition holds. For a test space let
\(r=\dim K,\ u_i=\dim(K\cap U_i)\). For distinct indices one has
\begin{equation}\label{eq:ineq}
\begin{gathered}
 0\le r\le5h,\qquad 0\le u_i\le\min(r,3h),\qquad u_i+u_j\le r+h,\\
 u_i+u_j+u_l\le2r,\qquad 2u_i+u_j+u_l+u_m\le3r .
\end{gathered}
\end{equation}
Triple intersections are zero, giving the penultimate inequality.
For the last one sum \(u_j\le r-u_i+\dim(K\cap L_{ij})\) over the
three neighbours and use directness.

Reorder the \(u_i\) nonincreasingly, independently of the weights.
The following rows, with the last entry repeated twice, suffice.
\[
\begin{array}{c|rrrrr}
  &r&u_1&u_2&u_3&u_4,u_5\\ \hline
 O&0&0&0&0&0\\
 E&1&1&1&0&0\\
 W&2&2&1&1&0\\
 S&3&3&1&1&1\\
 D&3&2&2&2&1\\
 V'&5&3&3&3&3
\end{array}
\]
More precisely, take a nonnegative combination of total mass \(h\)
with the same \(r\) and all other coordinates at least the given ones.
To construct it, let
\(b=\max(r/5,u_1/3,u_1+u_2-r)\le h\).
Assign \(h-b\) to \(O\). If \(b=r/5\), assign the rest to \(V'\).
If \(b=u_1/3\), give \((r-3b)/2\) to \(V'\) and the rest to \(S\),
using \(u_2\le r-2b\).

Otherwise \(b=u_1+u_2-r>0\). Set
\[
 x=u_1/b-1,\qquad y=u_2/b-1,\qquad
 s=\max(0,2u_3/b-x-2y).
\]
We have \(0\le y\le x\le2\) and \(r=b(1+x+y)\).
Since \(u_3\le\min(r-b,u_2)\), one has \(s\le\min(x,2-x)\).
Let \(t=y/x\) if \(x>0\), and \(t=0\) otherwise. The coefficients
of \(E,W,S,D,V'\), in that order, are
\[
 b\left(1-\frac{x+s}{2},\ s(1-t),\
        \frac{(x-s)(1-t)}2,\ st,\ \frac{(x-s)t}2\right).
\]
They reproduce \(r,u_1,u_2\) exactly. The last entries are
\(b(x/2+y+s/2)\) and \(b(x/2+y-s/2)\). These dominate \(u_3,u_4\)
by the definition of \(s\), the ordering, and
\(u_3+u_4\le b(x+2y)\) from \eqref{eq:ineq}.
The rearrangement inequality now gives \(F_U\le hF_*\).

For the reverse inequality use, in the order of the rows, zero,
a single edge, two incident edges summed, a member, the sum of the
three edges of a triangle, and \(V\). The triangle sum has dimension
\(3h\), since its opposite edge meets the member at the remaining
vertex trivially. It meets each inside member in at least \(2h\)
dimensions and each outside member in at least \(h\). Permute the
labels to match the weights. This proves equality.
\end{proof}

\section{One mixed intersection}\label{sec:read}

\subsection{A triangle calculation}
The star condition implies that any two members span \(V\) and that
all triple intersections vanish. Its augmented complex has dimensions
\(10h\to15h\to5h\). Consequently \(\beta_0=\beta_1\) and all higher
Betti numbers vanish.

Fix a partition of the labels into \(T=\{i,j,l\}\) and \(\{a,b\}\).
Let
\[
 D=L_{ij}\oplus L_{il}\oplus L_{jl},\qquad
 P_s=L_{sa}+L_{sb},\qquad M_s=P_s\cap D\quad(s\in T).
\]
Inside \(U_s\), the intersection with \(D\) is the sum of its two
incident triangle edges. Hence \(\dim M_s=h\), and \(M_s\) projects
isomorphically onto either such edge by the star condition. In
particular the \(M_s\) are pairwise disjoint apart from zero.

Quotient the complex by the exact subcomplex on \(a,b\), which already
spans the augmentation. The two columns \(sa,sb\) at \(s\) embed
with image \(P_s\). After eliminating them, the only remaining
differential goes from the three triangle edges to
\(\bigoplus_{s\in T}U_s/P_s\). To describe its kernel, sum the signed
incident vectors at each vertex \(s\). They must give a vector in
\(M_s\), and the three resulting vectors add to zero in \(D\).
Conversely such a relation gives a unique triangle cycle, since in
each edge coordinate the two contributions are opposite. We obtain
\begin{equation}\label{eq:kernel}
 H_1(C_\bullet(U))\simeq
 \ker\left(\bigoplus_{s\in T}M_s\longrightarrow D\right)
 \simeq M_i\cap(M_j+M_l).
\end{equation}

In \(V/D\), the images of \(P_j,P_l\) are also the images of
\(U_j,U_l\). They are complementary \(h\)-spaces. It follows that
\((P_j+P_l)\cap D=M_j+M_l\). Since
\(M_i=(L_{ij}+L_{il})\cap P_i\), formula~\eqref{eq:kernel} proves
\eqref{eq:readout} on taking \((i,j,l,a,b)=(1,2,4,3,5)\).
It also proves the same assertion after any permutation of the
labels. The dimension is at most \(h\).

\begin{prop}\label{prop:derived}
For size one let \(M\) be the matroid of the ten lines, with one
nonzero column chosen on each. In the derived matroid \(\delta M\)
of this representation one has
\[
           \beta_1=5-\rk_{\delta M}\{\st(1),\ldots,\st(5)\}.
\]
\end{prop}
\begin{proof}
A circuit vector is the relation on its columns, extended by zero to
the other coordinates. The derived matroid is represented by one such
vector for each circuit~\cite{OW}. At each star there is a unique
relation up to scale. Choosing five multiples of these relations
whose sum vanishes means precisely that opposite coefficients occur
at the ends of every edge. This is the cycle condition, and \(C_2=0\).
\end{proof}

\subsection{A family realizing the full range}\label{subsec:pencil}
For later use note that every restriction to four labels has the same
normal form. Deleting one of its six edges leaves the union of two
three-edge stars sharing their common edge. These span \(V\), so the
remaining five blocks sum directly. Hence the kernel of the map from
all six blocks to \(V\) projects isomorphically onto each block. After
choosing coordinates this gives
\begin{equation}\label{eq:six}
 V\simeq H^6/\operatorname{diag} H,\qquad H=k^h,\qquad
         (12,13,14,23,24,34)
\end{equation}
as the order of the six coordinate slots. Each of the four members
is the sum of its three incident slots. This also proves the assertion
about all proper subfamilies.

Equivalently, let \(x,y,z,u,v:H\to H^5\) be the coordinate embeddings
and \(w=-x-y-z-u-v\). Assign these six maps in the order
\eqref{eq:six}. For \(T\in\GL(H)\) take the fifth member to be
\begin{equation}\label{eq:pencil}
 U_5(T)=\ker
 \mat{I&0&T&-I&0\\0&I&T&-I&I}.
\end{equation}
Its intersections with the first four members are the images of
\[
 B_1=xT+yT-z,\quad B_2=x+u+v,\quad
 B_3=y-uT+w,\quad B_4=z+v+w.
\]
This follows by restricting the two equations to the four stars.
Every coefficient on the three incident slots is invertible.
Moreover \(B_1-B_2-B_3+B_4T=0\) in \(V\). In coordinates three to
five, the first three columns are
\[
   \mat{-I&0&-I\\0&I&-I-T\\0&I&-I}.
\]
The matrix is invertible, so any three of the \(B_i\) span \(U_5(T)\)
directly. We have the star condition.

Eliminating the six old edges in the complex identifies copies at the
two ends, leaving six \emph{independent} slots and the fifth member.
On the latter the only remaining relation is the one just displayed,
parametrized by \(H\). In the six independent slots its value is
\(\operatorname{diag}(T-I)\), meaning the map
\(s\mapsto((T-I)s,\ldots,(T-I)s)\). Thus
\begin{equation}\label{eq:family}
                         d(U)=\dim\ker(T-I).
\end{equation}
When \(|k|>2\), use diagonal matrices with entries \(1\) and a
second nonzero scalar. Over \(\F_2\), to obtain \(d\ge1\) take one
unipotent Jordan block of size \(h-d+1\) and \(d-1\) unit blocks.
For \(d=0\) and \(h\ge2\) use the companion matrix of \(t^h+t+1\).
For \(h=1\) over \(\F_2\), each new line in an old star must be the
sum of its three basis vectors. They force the fifth member, so there
is only the case \(T=1\). This finishes Theorem~\ref{thm:main}.
For the padding assertion, take the projection to the original space
when \(c\ge0\), which can only improve the objective. When \(c<0\)
the entire padded space is optimal.

\begin{cor}\label{cor:fixed}
Within the fibre \(hF_*\), except for \(k=\F_2,\ h=1\), a fixed
set of embedded edges determines the Betti numbers if and only if
the omitted edges form a matching.
\end{cor}
\begin{proof}
A matching leaves three spanning edges at each vertex. Conversely
if two omitted edges meet, relabel them \(15,35\). In
\eqref{eq:pencil} the other eight edges stay fixed while \(d(U)\)
takes all values.
\end{proof}

\section{Counting flags by common transversals}\label{sec:compression}

Work over \(\F_q\) in the size-one fibre. A \emph{transversal} is a
two-dimensional subspace \(W\) meeting every \(U_i\) nontrivially.
Let \(m\) count them. For a three-element set \(T\) write
\[
 D_T=\sum_{e\subset T}L_e,\qquad R_p=D_T\cap U_p,\quad
 R_r=D_T\cap U_r,\qquad \{p,r\}=[5]\setminus T ,
\]
where an edge in a sum is always a two-element set. The space \(D_T\)
has dimension three and meets each inside member in its two incident
lines summed. Each outside intersection is a line. Indeed, if it had
dimension at least two it would meet each inside plane in \(D_T\),
putting a third incident edge in the span of two others. The same
argument shows that \(R_p,R_r\) have no zero coordinate in the
triangle basis. Define
\begin{equation}\label{eq:bits}
 b_{e,T}=[\dim(L_e+R_p+R_r)\le2],\qquad e\subset T .
\end{equation}
Two positive bits on the same triangle force \(R_p=R_r\), since a
plane containing two coordinate lines cannot contain a vector with
three nonzero coordinates. Thus the possible patterns are \(000\),
the three permutations of \(100\), and \(111\). The last is equivalent
to \(L_{pr}\subset D_T\).

\begin{theorem}\label{thm:compression}
On the size-one fibre the complete flag multiset \(\cF_U\)
and the data \((m,(b_{e,T})_{e\subset T})\) determine each other.
\end{theorem}
\begin{proof}
Write a flag as \(K_1<W<Y<K_4\) in order of dimension. The multiset
determines \(m\) by projection. We can require \(K_1=L_e\) by requiring
contact with both endpoints. We can also require \(Y=D_T\) by
demanding intersection dimension at least two at all three vertices
of \(T\). Indeed, their planes in \(Y\) force it to contain the three
edge lines. With both requirements, a transversal \(W\) between them
must contain \(L_e,R_p,R_r\), and these conditions suffice. For
\(e\subset T\) their span has dimension at least two. There are
therefore exactly \(b_{e,T}\) choices for \(W\), each giving \(q+1\)
flags.

For the converse, fix the second row \(u_i=\dim(W\cap U_i)\).
On this set of two-planes define indicators
\[
              E_e=[L_e\subset W],\qquad H_T=[W\subset D_T].
\]
We first explain why it suffices to sum \(1,E_e,H_T,E_eH_T\) on each
such set. We only need terms with \(u_i=1\) on the labels of their
indicators.

For the choice of \(K_1\) inside \(W\), the labels with \(u_i=0,2\)
have fixed answers. Each label with \(u_i=1\) marks a point of
\(\PP(W)\). Coincidences occur only in pairs and are recorded by
\(E_e\). Thus the number of choices giving any prescribed first row
is affine linear in these indicators.

For the choice of \(Y\) above \(W\) select a projective point of
\(V/W\). The \(i\)-th dimension increases precisely when the point
belongs to \(A_i=(U_i+W)/W\), of dimension \(3-u_i\).
Ignore the automatic increases with \(u_i=0\). Single and double
incidence counts are fixed since \(A_i+A_j=V/W\). A triple increase
requires all three \(u_i=1\), since an increase from two would give
\(Y=U_i\). The triple then has count \(H_T\). Four increases are
impossible since the corresponding six lines already span \(V\).
Inclusion-exclusion gives an affine linear expression in the \(H_T\).
Given \(Y\), every dimension one becomes two at the next step and
every three stays three. For a dimension two the unique hyperplane
giving an increase is \(Y+U_i\), distinct for different \(i\).
The number of choices for the last row therefore depends only on
the third. Multiplying the counts proves the assertion about the
four types of sums.

To compute a sum, fix the required entries equal to one. Every
marginal omitting a label outside the indicators is known, because
any four members have the fixed normal form \eqref{eq:six}.
It suffices to know the sum at \(u=(1,1,1,1,1)\). Indeed, no
transversal can be contained in a member, since it would then
contain all four of that member's incident lines. So the all-ones
entry is the only possibly nonzero entry with no zero coordinate.
Successively recover entries with more zeros by subtracting from
the corresponding marginal, freeing one zero coordinate at a time.

It remains to evaluate the sums on transversals. The constant
contributes \(m\).
\begin{itemize}
\item For \(E_e\) take \(T=[5]\setminus e\). In \(V/L_e\), the choices
are the projective points common to the three distinct hyperplanes
\((U_i+L_e)/L_e\), \(i\in T\). Their intersection has dimension one
or two. In the second case the lifted intersection equals each
pairwise intersection upstairs and hence contains all three edges
of \(T\). Conversely \(L_e\subset D_T\) makes all three lifted spaces
contain \(D_T\), since \(L_e\) lies outside each inside member.
Thus the count is \(q+1\) for pattern \(111\) and one otherwise.
\item For \(H_T\) count planes in \(D_T\) containing \(R_p,R_r\).
They meet the three inside members automatically. The count is
again \(q+1\) for \(111\) and one otherwise.
\item For \(E_eH_T\) with \(e\subset T\) the count is \(b_{e,T}\).
For \(e\cap T=\varnothing\) it is \(q+1\) for \(111\) and zero otherwise.
If \(e\) has exactly one endpoint in \(T\), directness at that
endpoint makes the count zero.
\end{itemize}
This determines all the required sums.
\end{proof}

\subsection{Characteristic at least five}\label{subsec:char5}
Use the family \eqref{eq:pencil} with \(T=t\in k^\times\). Use
\(\xi,\eta,\zeta,\mu,\nu\) for the coordinates dual to \(x,y,z,u,v\).
For a member cut out by the independent forms \(\alpha_i,\alpha'_i\)
put \(\omega_i=\alpha_i\wedge\alpha'_i\). A two-plane with basis
\(p,r\) meets that member precisely when \(\omega_i(p,r)=0\).
For the first four members take
\[
 \mu\wedge\nu,\quad \eta\wedge\zeta,\quad
 (\xi-\zeta)\wedge(\xi-\nu),\quad
 (\xi-\eta)\wedge(\xi-\mu).
\]
Using the two rows of \eqref{eq:pencil} for \(\omega_5\), expansion gives
\begin{equation}\label{eq:pluecker}
 \omega_5-\omega_4-t\omega_3+t\omega_2
               =(1+t)\xi\wedge\nu-\omega_1 .
\end{equation}
For \(t\ne-1\), the span of the five forms is independent of \(t\).
In particular the set of transversals itself is constant after
\emph{every} field extension.

Here are the two other checks for Theorem~\ref{thm:compression} and
\eqref{eq:edgerank}. With columns in the order \eqref{eq:six} followed
by \(15,25,35,45\), the line matrix has the form
\[
  \left[I_5\ \middle|\ 
  \begin{matrix}
   -1&t &1&-1&-1\\
   -1&t &0& 0&-1\\
   -1&-1&0&-1& 0\\
   -1&0 &1&-1-t&-1\\
   -1&0 &1&-1& 0
  \end{matrix}\right].
\]
Its five-column determinants, up to sign, have the following counts
over \(\Z[t]\).
\begin{equation}\label{eq:minors}
 \begin{array}{c|rrrrrrr}
   &0&1&t&t^2&1+t&t(1+t)&1+t+t^2\\ \hline
 \#&70&89&64&8&16&4&1
 \end{array}
\end{equation}
For a triangle choose its three columns \(l_1,l_2,l_3\) in edge
order. For an outside member \(p\), a vector along \(R_p\) has
coordinates \(r_i(p)=\omega_p(l_{i+1},l_{i+2})\) in this basis,
with indices modulo three. For the other outside member \(r\), the
bit of the \(i\)-th edge tests the vanishing of
\begin{equation}\label{eq:delta}
 \Delta_i=r_{i+1}(p)r_{i+2}(r)-r_{i+2}(p)r_{i+1}(r).
\end{equation}
The thirty polynomials \(\Delta_i\) consist, up to sign, of twenty
zeros, seven copies of \(1+t\) and three of \(t(1+t)\).
Both lists can be verified by the following short arithmetic procedure.
For each five-subset of columns expand its determinant at \(0,1,-1\).
Only two columns involve \(t\), so the three integer values determine
the polynomial. For each three-subset of vertices evaluate the three
expressions \eqref{eq:delta} at \(0,1,2,3\) over the integers. For a
triangle through 5 at most two columns vary and only one column occurs
twice in each product. For other triangles just \(\omega_5\) can vary.
Thus the degree is at most three and ordinary interpolation suffices.

For \({\rm char}\,k\ge5\), take \(t=1\) and any
\(t'\notin\{0,1,-1\}\) with \(1+t'+(t')^2\ne0\). Over \(\F_5\)
take \(t'=2\), and for larger fields at most five elements have
been excluded. The labelled bases coincide by \eqref{eq:minors},
hence all ranks coincide. The bits agree by \eqref{eq:delta}.
Theorem~\ref{thm:compression} applies over every finite extension,
whereas \eqref{eq:family} gives \(d=1,0\), respectively.

\begin{cor}\label{cor:sums}
No collection of observations giving only the isomorphism type of
each \emph{pair} of sums of edge spaces can recover homology on the
size-one fibre over \(\F_5\), even together with all the flag counts
in Theorem~\ref{thm:flags}. Three sums suffice over every field.
\end{cor}
\begin{proof}
Two subspaces up to simultaneous change of basis are classified by
their dimensions and the dimension of their sum in the given ambient
space. All these numbers follow from \(r_U\). For three sums use
\eqref{eq:readout}.
\end{proof}

\begin{remark}\label{rem:flags5}
As a numerical check for \(q=5\), both configurations give
\(5\,362\) arrays among \(22\,661\,496\) complete flags, with every
multiplicity the same. For a direct enumeration, generate the
\(20\,306\) two-planes by joining pairs of distinct projective points
and retaining each projective line once. For each such \(W\)
there are \(31\) choices of \(Y/W\) and then six choices each below
\(W\) and above \(Y\). Tally the arrays using
\(\dim(K\cap U_i)=\dim K+3-\dim(K+U_i)\).
The \(1\,024\) ranks in \eqref{eq:edgerank} also agree entry by
entry. At ranks zero through five, the counts are
\(1,10,45,130,280,558\). Direct elimination gives boundary ranks
\(9,10\), respectively. These checks are independent of the proof by
compression.
\end{remark}

\section{Completing a partially observed configuration}\label{sec:complete}

We turn to Theorem~\ref{thm:queries}. The exceptional fibre and
\(h\) remain fixed. When two unobserved edges meet, relabel them
\(35,45\). We may fix all other edges at their values on a given
input. They determine the first four members and the spaces
\(L_{15},L_{25}\).

\subsection{Coordinates for completions}
Use \eqref{eq:six}. A block column below is written as a tuple of
maps \(H\to H\) in the six slots, then projected into \(V\).
The two observed contacts with member 5 have the unique normalized
parametrizations
\[
    W_1=(I,B,C,0,0,0),\qquad W_2=(-I,0,0,D,E,0)
\]
with \(B,C,D,E\in\GL(H)\). Put
\[
    X_1=B^{-1},\quad Y_1=C^{-1},\quad X_2=D^{-1},\quad Y_2=E^{-1}.
\]
The local data \(u=(X_1,Y_1,X_2,Y_2)\) satisfy the condition
\begin{equation}\label{eq:local}
 \cA:\qquad X_1,Y_1,X_2,Y_2,\ I+X_2-X_1,\ I+Y_2-Y_1
                 \quad\text{are invertible}.
\end{equation}
Indeed \(W_1H+W_2H\) meets \(U_4\) trivially, since its intersection
with \(U_4\) would lie in \(L_{45}\). Modulo \(U_4\), a relation would
give \(x-y=Bx=Dy=z\), hence \((I+X_2-X_1)z=0\).
Quotienting by \(U_3\) gives the other test. These implications
reverse for the two trivial-intersection tests.

Set \(T_1=X_1,\ T'_1=Y_1,\ T_2=I+X_2,\ T'_2=I+Y_2\) and write
\(\mathcal T=(I,T_1,T'_1,T_2,T'_2)\).

\begin{lemma}\label{lem:completion}
For fixed \(u\) satisfying \eqref{eq:local}, the completions are in
bijection with pairs \(P,Q\in\End(H)\) satisfying
\begin{align}
 \cE_P:\ & I-TP\ \text{is invertible for every } T\in\mathcal T ,
                                                        \label{eq:P}\\
 &Q,\ Q-P,\ I-S_1Q,\ I-S_2Q\ \text{are invertible},     \label{eq:Q}\\[-3pt]
 &\hspace{12mm}S_i=(I-T_iP)^{-1}(T'_i-T_i)\quad(i=1,2).\notag
\end{align}
The corresponding value of \(d(U)\) is \(\dim\ker P\).
\end{lemma}
\begin{proof}
Put \(\Lambda=I-P\). Use \(W_1,W_2\Lambda\) and the following two
columns for the four contacts at 5,
\begin{align*}
 W_3&=(0,P-B,0,P-D\Lambda,0,Q),\\
 W_4&=(0,0,P-C,0,P-E\Lambda,P-Q).
\end{align*}
Their sum in the slots is \((P,P,P,P,P,P)\), hence zero in \(V\).
Conversely, the relation at vertex 5 projects isomorphically onto
every contact. Normalize its first component to \(W_1\).
The second is \(W_2\Lambda\) for some invertible \(\Lambda\).
Reading the first slot forces \(P=I-\Lambda\). The other slots
force the two displayed columns, with \(Q\) uniquely determined
by the slot \(34\) of the third column.

Invertibility of \(\Lambda,P-B,P-C,P-D\Lambda,P-E\Lambda\) is
equivalent to \eqref{eq:P}. Together with invertibility of \(Q,Q-P\)
this imposes directness at the four old stars. By \eqref{eq:local},
the first two columns with either remaining column span a
\(3h\)-space, and the relation gives the same space \(U_5\) for
both choices. Any three columns sum directly. Its contacts with
\(U_3,U_4\) have the correct dimension by the same local tests.
For the contact with \(U_1\), the images of \(W_2\Lambda,W_3\) must
be independent modulo \(U_1\). A relation is equivalent to
\[
     D\Lambda x+(P-D\Lambda)y=E\Lambda x=Qy .
\]
Eliminating \(x\) gives the test that
\((I-DE^{-1})Q-(P-D\Lambda)=D(I-T_2P)(I-S_2Q)\)
be invertible. For \(U_2\), eliminating the first column gives the test
\((I-BC^{-1})Q-(P-B)=B(I-T_1P)(I-S_1Q)\). This proves the bijection.
As in \eqref{eq:family}, the first six edges leave six independent
slots. The relation at 5 vanishes in those slots precisely on
\(\ker P\).
\end{proof}

\subsection{A completion with maximal homology}
\begin{prop}\label{prop:maximal}
Every \(u\) satisfying \eqref{eq:local} has a completion with \(d=h\).
\end{prop}
\begin{proof}
Set \(P=0\), \(A=Y_1-X_1\), \(A'=Y_2-X_2\).
For \(R=Q^{-1}\) the conditions reduce to invertibility of
\(R,R-A,R-A'\). Over an infinite field use the product of the
three nonzero determinant polynomials. Over \(\F_q\) a uniform
matrix is singular with probability at most
\((1-q^{-h})/(q-1)\), by a union bound over kernel lines.
This proves the assertion for \(q\ge4\).

For \(q=3,\ h=1\), failure would mean that \(A,A'\) are the two
different nonzero scalars. Then \(Y_i=-X_i\) and \(X_1\ne X_2\),
contradicting at least one of the last two tests in \eqref{eq:local}.
For \(q=3,\ h\ge2\) suppose, interchanging the shifts if necessary,
that \(A\ne0\), and choose a basis with \(v=Ae_1\ne0\). Through column
\(h-1\), maintain independence in each of the three matrices and
keep \(v\) outside the span of the columns of \(R\) already chosen.
At step \(j\le h-1\) at most \(3^j+2\cdot3^{j-1}<3^h\) choices are
excluded. At the final step avoid three affine hyperplanes. The first
two directions are distinct, for otherwise \(v\) would be in the first
span. Their overlap prevents the three hyperplanes from covering the
space. If both shifts are zero the result is immediate.

For \(q=2,\ h=1\) the shifts vanish. At \(h=2\), enumerate the
\(6^4\) quadruples of invertible matrices and retain the \(256\) passing
\eqref{eq:local}. Testing the six invertible \(R\) gives respectively
\(120,120,16\) quadruples with \(1,2,6\) solutions. At \(h=3\) every
pair of shifts works, even without \eqref{eq:local}. Here is a finite
check. Encode matrices as nine-bit words in row-major order. Form the
set \(G\) of the \(168\) words of rank three by binary elimination.
For \(0\le a<512\) form \(J_a=\{x\in G:x\mathbin{\mathrm{xor}}a\in G\}\).
The minimum of \(|J_a\cap J_b|\) over the \(512^2\) pairs is eight,
attained \(2\,646\) times.

For \(q=2,\ h>3\), choose a nonzero vector \(x\) and a nonzero form
annihilating \(Ax,A'x\). Use these as the first domain vector and
first target coordinate. Both shifts have upper left entry zero.
Take \(R=\operatorname{diag}(1,R_0)\). Eliminating the first entry
in each translated matrix leaves \(R_0\) and two fixed translates.
Induction from the unrestricted three-dimensional case completes
the proof.
\end{proof}

Run a deterministic algorithm on an input with \(d<h\). If it stops
with two adjacent edges unread, Proposition~\ref{prop:maximal} supplies
an input with the same transcript and \(d=h\). Thus on every such
input it needs at least eight queries. This also applies to a
zero-error randomized algorithm. For a fixed input it suffices to
choose one alternative per pair of adjacent edges, a finite set on
which a common random seed is correct almost surely. Together with
Corollary~\ref{cor:fixed} this proves the exact assertion in
Theorem~\ref{thm:queries}.

\begin{remark}\label{rem:seven}
Over fields of size at least seven, every local observation in
\eqref{eq:local} extends to every \(d\). Over \(\F_q\), choose \(P\)
uniformly of rank \(h-d\). For any fixed \(T\) of rank \(r\),
failure of \(I-TP\) requires \(TPx=x\) on some line in \(\im T\).
For a representative \(x\), conditional on \(Px\ne0\) its image is
uniform on nonzero vectors. Thus the failure probability is at most
\[
     \frac{q^r-1}{q-1}\,\frac{q^{h-r}}{q^h-1}\le\frac{1}{q-1}.
\]
This covers all five tests by a union bound. With such \(P\) fixed,
a uniform \(Q\) meets the four tests in \eqref{eq:Q} with positive
probability by the same argument, conditioning on its rank for the
last two. Over infinite fields factor \(P\) through a space of
dimension \(h-d\) and impose a nonzero minor of that size. Each
additional determinant in \eqref{eq:P} is nonzero as a polynomial,
by setting \(P=0\), and the four in \eqref{eq:Q} are nonzero
polynomials in \(Q\).
\end{remark}

\section{What seven adaptive queries reveal}\label{sec:seven}

Throughout this section \(k=\F_q\). Set
\[
    \eta_j=\prod_{i=1}^j(1-q^{-i}),\quad \eta_0=1,\qquad
    \eta=\lim_{j\to\infty}\eta_j.
\]
These quantities are bounded away from zero uniformly over the
fields, and \(\eta_j-\eta\le2q^{-j-1}\). The exponent \(\gamma>0\)
in an error \(O(q^{-\gamma h})\) may decrease from line to line.
It and all implied constants in the application will be absolute.
We initially take \(h\) above a fixed numerical constant, so that
the integer parts in exponents proportional to \(h\) do not matter.
We handle bounded \(h\) separately at the end.

\subsection{A simultaneous independence estimate}
The following estimate permits two of the forbidden subspaces
to be arbitrarily close. This will handle \(Q\) and \(Q-P\) even
at \(P=0\).

\begin{lemma}\label{lem:avoid}
Let \(\pi_i:E\to E_i\), \(1\le i\le b\), be surjections of finite
vector spaces, with \(n_i=\dim E_i\ge m\). Partition the indices
into groups, at most one of which has size greater than one.
Write \(R_i=\im\pi_i^*\). Suppose that for every set \(J\)
meeting two or more groups,
\begin{equation}\label{eq:dual}
       \dim\sum_{i\in J}R_i\ge m+\delta+\sum_{i\in J}(n_i-m),
              \qquad 0\le\delta\le m .
\end{equation}
Take \(m\) independent uniform samples in \(E\). Let \(G_i\) be
the event that their images in \(E_i\) are linearly independent.
Then
\begin{equation}\label{eq:avoid}
 \Pr\left(\bigcap_i G_i\right)
   =\prod_{\text{groups }B}
          \Pr\left(\bigcap_{i\in B}G_i\right)
     +O_b\big(q^{-\lfloor\delta/(2b)\rfloor}\big).
\end{equation}
\end{lemma}
\begin{proof}
Put \(\ell=\lfloor\delta/(2b)\rfloor\). Expose the first \(m-\ell\)
samples. Except with probability \(O_b(q^{-\ell})\), their images
are independent in every target, by exposing one column at a time.
Let \(D_i\) be the forms in \(R_i\) killing the exposed vectors.
On success \(\dim D_i=n_i-m+\ell\).

With the same error bound, the sums \(\sum_{i\in B}D_i\) are direct
across groups. Indeed, otherwise choose a relation
\(\sum_{i\in J}f_i=0\), \(0\ne f_i\in D_i\), of minimal support
among those with at least one nonzero group sum. If \(t=|J|\)
the forms have rank \(t-1\). A relation on a proper subset would
either contradict minimality itself or have every group sum zero.
In the latter case subtracting a multiple removes one term while
preserving each group sum.

For fixed \(J\) the number of candidate tuples in the \(R_i\) with
sum zero is bounded by
\[
      q^{\sum_{i\in J}n_i-\dim\sum_{i\in J}R_i}
                    \le q^{(t-1)m-\delta}.
\]
For each of rank \(t-1\) the probability of killing all exposed
vectors is \(q^{-(t-1)(m-\ell)}\). Summing gives an exceptional
probability \(O_b(q^{-\delta+(b-1)\ell})\).

Condition on a good exposure. The remaining columns tested on the
spaces of forms from different groups give independent data.
For a singleton group, success requires independence of \(\ell\)
uniform columns in dimension \(n_i-m+\ell\), a probability
independent of the exposure. Only one group can have a varying
conditional probability. Keep that factor and average over the
exposed columns. Restoring the exceptional exposures changes the
joint probability and each group probability by \(O_b(q^{-\ell})\).
This proves \eqref{eq:avoid}.
\end{proof}

Apply Lemma~\ref{lem:avoid} with \(E=H\oplus H\), \(m=h\),
and projections modulo \(h\)-planes. Across groups it suffices that
each pair of planes has intersection dimension at most \(h-\delta\),
since the dual images are their annihilators. Include the vertical
plane \(0\oplus H\) as its own group. Conditional on avoiding it,
the samples span the graph of a uniform matrix \(Q\). The conditioning
has probability \(\eta_h\). Dividing \eqref{eq:avoid} by this probability
and applying the same estimate to each group with the vertical plane
shows that graph avoidance factors across groups with the same order
of error. A singleton factor is \(\eta_h\) up to that error.

For invertible \(P\), conditional on \(Q\) invertible, the event
in the next corollary says that \(P^{-1}Q\) has no nonzero fixed
vector. Its limiting conditional probability \(\eta\) is the classical
linear derangement probability, see Morrison~\cite[Proposition 21]{Morrison}.
We need an estimate uniform in the rank, down to \(P=0\).

\begin{cor}\label{cor:pair}
For fixed \(P\) of rank \(s\) and uniform \(Q\) one has, uniformly
for \(0\le s\le h\),
\[
     \Pr(Q,\ Q-P\text{ both invertible})
                    =\eta_h\eta_s+O(q^{-\gamma h}).
\]
\end{cor}
\begin{proof}
If \(s\ge h/2\), apply the graph estimate to the graphs of zero and
\(P\) in separate groups. Both factors are \(\eta_h\) up to exponential
error and \(\eta_s-\eta_h\) is exponentially small.
For \(s<h/2\), take independent changes of source and target to put
\(P=\operatorname{diag}(I_s,0)\). Condition on \(Q\) invertible.
Then \(Q-P\) is invertible exactly when the leading \(s\)-square
block of \(Q^{-1}\), subtracted from \(I_s\), is invertible. The
first \(s\) columns of \(Q^{-1}\) are uniform columns conditioned on
independence. Dropping the condition costs \(O(q^{s-h})\) in total
variation. The unconditioned block is uniform and gives \(\eta_s\).
\end{proof}

\subsection{Completions in every homology dimension}
Take \(u\) uniformly subject to \eqref{eq:local}. For \(s=h-d\)
sample \(P\) uniformly among matrices of rank \(s\), independently
of a uniform matrix \(Q\). Define \(\rho_d(u)\) to be the probability
that they satisfy \eqref{eq:P} and \eqref{eq:Q}.

\begin{prop}\label{prop:rho}
Uniformly in \(0\le d\le h\),
\begin{equation}\label{eq:rho}
            \E_{u\mid\cA}\left|\rho_d(u)-\eta^3\eta_{h-d}^6\right|
                      =O(q^{-\gamma h}).
\end{equation}
\end{prop}

\begin{proof}
Start with four independent uniform matrices in \(u\) before imposing
\(\cA\). The probability that a uniform \(a\times b\) matrix has rank
at most \(j\le\min(a,b)\) is at most
\(\eta^{-1}q^{-(a-j)(b-j)}\). This follows by choosing a \(j\)-space
containing the columns, using
\(\genfrac{[}{]}{0pt}{}{a}{j}_q\le\eta^{-1}q^{j(a-j)}\)
from the count of independent frames. In particular,
\(\Rk(I-X_1)\ge h/2\) except with probability \(O(q^{-h^2/4})\).
For each such \(X_1\), Corollary~\ref{cor:pair} gives probability
\(\eta^2+O(q^{-\gamma h})\) that \(X_2\) and \(I+X_2-X_1\)
are invertible. Imposing invertibility of \(X_1\) as well and
repeating for the independent pair \(Y_1,Y_2\) gives
\begin{equation}\label{eq:probA}
              \Pr(\cA)=\eta^6+O(q^{-\gamma h}).
\end{equation}
For sufficiently large \(h\), conditioning on \(\cA\) therefore
costs only a bounded factor in estimates of exceptional probabilities.

\smallskip
\noindent\emph{The tests on \(P\).}
We claim
\begin{equation}\label{eq:Prho}
     \E_{u\mid\cA}\big|\Pr_P(\cE_P\mid u)-\eta_s^5\big|
                        =O(q^{-\gamma h}).
\end{equation}
Write \(P=JL\) with independently uniform surjection
\(L:H\to k^s\) and injection \(J:k^s\to H\). Every \(P\) of the given
rank has equally many such presentations. The tests are invertibility
of \(I_s-LTJ\) for \(T\in\mathcal T\).

Fix \(L\). For \(s\le h/10\) first allow \(J\) to be a uniform
matrix, at total variation cost \(O(q^{s-h})\). Before the conditioning
on \(\cA\), the five row blocks \(LT\) consist of \(L\) and four
independent uniform \(s\times h\) matrices. The stack has full row
rank except with probability \(O(q^{5s-h})\), by extending the rows
of \(L\) successively. For every good stack the five \(LTJ\) are
independent uniform \(s\times s\) matrices. This gives the asserted
mean absolute error also after imposing \(\cA\), and includes \(s=0\).

For \(s>h/10\), take \(s\) independent uniform vectors in \(k^s\oplus H\).
Use the seven surjections
\[
             (x,y)\longmapsto x,\quad y,\quad
                         x-LTy\quad(T\in\mathcal T)
\]
as singleton groups. Among the six with \(s\)-dimensional target,
any two dual images span dimension at least \(s+\lfloor s/2\rfloor\)
outside an exceptional set of \(u\) of exponentially small probability.
Indeed the excess over \(s\) is \(\Rk L(T-T')\), allowing \(0\) in
the list of \(T\)'s. Before conditioning, this is the rank of
\(\pm L\) or of a uniform \(s\times h\) matrix. The projection to
\(y\) and any of the other projections already have dual images
spanning the whole dual. These two observations verify
\eqref{eq:dual} with \(m=s,\ \delta=\lfloor s/2\rfloor\), including
the extra \(h-s\) in the dimension of the \(y\)-target.

Condition on the \(x\)-columns forming a basis and the \(y\)-columns
being independent. Right multiplication of the latter by the inverse
of the former gives a uniform injection \(J\). The probability of
these conditioning events is \(\eta_s\eta_h/\eta_{h-s}\), uniformly
positive. By \eqref{eq:avoid} the other five tests have conditional
joint probability \(\eta_s^5+O(q^{-\gamma h})\) on the good set.
In both ranges the average absolute error over \(u,L\) is exponentially
small. Averaging over \(L\) proves \eqref{eq:Prho}.

\smallskip
\noindent\emph{The tests on \(Q\).}
On \(\cE_P\), the graph of \(Q\) must meet each of
\[
 A_0=\{(v,0)\},\quad A_P=\{(v,Pv)\},\quad
 D_i=\{(S_i v,v)\}\quad(i=1,2)
\]
only at zero, with \(v\in H\). Put \(A_0,A_P\) in one group and take
the two \(D_i\) and the vertical plane separately. Both \(A_0,A_P\)
meet both \(D_i\) trivially, since
\[
        I-S_iP=(I-T_iP)^{-1}(I-T'_iP).
\]
The only remaining separations to check are the ranks of \(S_1,S_2\)
and \(S_1-S_2\). Fix \(P,X_1,X_2\) with the inverses in the
definitions of the \(S_i\) defined. Before any restrictions on
\(Y_1,Y_2\), the two \(S_i\) are independent uniform matrices.
The probability that any of the three ranks is below \(h/2\) is
\(O(q^{-h^2/4})\). We bound the intersection of this bad event with
\(\cE_P\) and \(\cA\), then divide only by \(\Pr(\cA)\). In particular
there is no loss from conditioning on a rare rank for \(P\).

For all remaining \(u,P\) passing \eqref{eq:P}, the graph estimate
and Corollary~\ref{cor:pair} give the probability of \eqref{eq:Q} as
\[
       \eta^2\Pr_Q(Q,\ Q-P\text{ both invertible})
                     +O(q^{-\gamma h})
       =\eta^3\eta_s+O(q^{-\gamma h}).
\]
Multiplying by the indicator of \(\cE_P\), averaging over \(P\), and
using \eqref{eq:Prho} proves \eqref{eq:rho}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:queries}}
For each \(d\) choose uniformly from all configurations in the fixed
space \(\F_q^{5h}\) with profile \(hF_*\) and \(d(U)=d\).
For the asymptotic upper bound take \(h\) sufficiently large.
Omit any fixed pair of incident edges and observe the other eight.
These observations determine the first four members in the labelling
of Section~\ref{sec:complete}. They are uniformly distributed among
the possible four-member configurations, by transitivity of change
of basis. Choose a normalization for each such configuration once
and for all. Conditional on these members, \(u\) specifies the two
remaining observations uniquely. By Lemma~\ref{lem:completion} the
number of completions in dimension \(d\) is \(\rho_d(u)\) times a
constant depending only on \(q,h,d\). Relative to the uniform law
on \eqref{eq:local}, the density of \(u\) is therefore
\[
                 \rho_d(u)/\E_{u\mid\cA}\rho_d(u).
\]
By \eqref{eq:rho} the denominator is bounded below and the mean
absolute difference of this density from one is \(O(q^{-\gamma h})\).
Thus the laws of any such eight observations in any two layers
\(d,d'\) have total variation distance \(O(q^{-\gamma h})\).

Fix a random seed of a seven-query algorithm. At least three distinct
edges are left unread, hence some two share a vertex. Order the
\(30\) incident pairs once and for all. Split any event of transcripts
according to the first unread pair in this order. Each part is
decidable from the eight edges avoiding the corresponding pair.
Indeed, simulate the algorithm, rejecting that part as soon as either
edge of the pair would be queried. Otherwise the entire transcript
and the chosen pair are known. Summing the bounds for the parts and
averaging over the independent seed shows that the laws of the
transcript, including the seed, differ by \(O(q^{-\gamma h})\) across
layers.

Take \(d\) uniformly in \(\{0,\ldots,h\}\) and then use the input law
of that layer. The joint law of \(d\) and the transcript is within
\(O(q^{-\gamma h})\) of the product of its marginals, by averaging
the pairwise comparisons. Under the product law any estimate in the
given range is correct with probability \(1/(h+1)\). The minimum
success probability is at most the average, and an independent uniform
guess gives the lower bound.

For \(1\le h<h_0\), with \(h_0\) any fixed absolute cutoff needed
above, the union bounds of Remark~\ref{rem:seven} give
\(1-9/(q-1)\le\rho_d(u)\le1\) for every \(u\) and \(d\).
The main term in \eqref{eq:rho} is also \(1-O(q^{-1})\), and the
two-matrix estimate follows to this accuracy by a union bound as
well. Hence for \(q\ge 19\) the same density argument works with
error \(O(q^{-1})\). Take \(\gamma\le1/h_0\) and enlarge \(C\)
for the finitely many remaining pairs, including \(q=2,h=1\).
\hfill\(\square\)

\appendix
\section{The finite field threshold for flags}\label{sec:small}

We finish Theorem~\ref{thm:flags}. By
Proposition~\ref{prop:qflags} or direct projection to any single
row, equality of complete flag multisets implies equality of profiles.
Thus Theorem~\ref{thm:main} reduces necessity to the size-one fibre.
For sufficiency it remains to treat characteristics two and three.
We include the arithmetic details so that the small checks require
no classification of configurations or tables of matroids.

\subsection{Fields of order at most four}\label{subsec:small}
Use the six slots in \eqref{eq:six} with \(h=1\). A fifth member is
the kernel of a surjection to \(k^2\) whose six column images
\(p_{12},\ldots,p_{34}\) sum to zero. Any two at the same vertex
are independent, since the new contact has three nonzero coordinates
in its old star. Take \(p_{12},p_{13}\) to be the standard basis.
This fixes the target coordinates uniquely. Three more columns are
free and the last is determined. In a star with ordered slots
\(e,f,g\), form a vector \(v_i\in k^6\) supported there with entries
\[
       \det(p_f,p_g),\quad\det(p_g,p_e),\quad\det(p_e,p_f).
\]
Use \(\pi:k^6\to k^5,\ (z_1,\ldots,z_6)\mapsto(z_j-z_6)_{j=1}^5\).
These \(v_i\) lift the four new edge lines. The following table
records the entire enumeration. The last column counts base sets
occurring for both values of \(d\).
\[
\begin{array}{c|r|rr|rr}
 q&q^6& d=0&d=1&\text{distinct base sets}&\text{mixed}\\ \hline
 2&64&0&1&1&0\\
 3&729&1&12&13&0\\
 4&4096&24&93&59&0\\
 5&15625&279&454&562&32
\end{array}
\]
Here and below a base set is the set of labelled five-subsets with
nonzero determinant. It determines all the ranks, by extension of
independent subsets to bases. A reproduction of the table uses the
following loop. Use \(k=\F_2[s]/(s^2+s+1)\) in the third row.
\begin{enumerate}
\item For each \((p_{14},p_{23},p_{24})\in(k^2)^3\) compute \(p_{34}\)
by subtraction. Skip if any of the twelve specified entries of the
four \(v_i\) vanishes.
\item Skip if any triple from \(\pi v_1,\ldots,\pi v_4\) has rank below
three. These are exactly the remaining star conditions. Increment
the column for \(d=4-\Rk[v_1\ \cdots\ v_4]\). This formula follows by
eliminating the old edges in the six independent slots.
\item Form \(M=[\pi e_1\ \cdots\ \pi e_6\ \pi v_1\ \cdots\ \pi v_4]\).
For each five-subset \(J\) of its ten columns record
\([\det M_J\ne0]\). Use the resulting \(252\)-bit vector as a key,
and adjoin \(d\) to the set at that key, initially empty. Count
the keys and the keys carrying both values.
\end{enumerate}
In particular the edge ranks alone distinguish the two possibilities
in the first three rows.

\subsection{A replacement preserving the transversal set}
Take the first four members as in Section~\ref{subsec:pencil} and
choose six nonzero coefficients \(a,b,c,d_0,e,f\). Set
\begin{align*}
  v_1&=ax+by+cz,& v_2&=-ax+d_0u+ev,\\
  v_3&=-by-d_0u+fw,&v_4&=-v_1-v_2-v_3 .
\end{align*}
Keep the fifth member \(\spn{v_1,v_2,v_3}\) fixed. Replace the
\emph{fourth} member by the kernel in \eqref{eq:pencil} at \(t=-1\).
By \eqref{eq:pluecker} the span of the first four exterior forms
is unchanged. Thus with the fixed fifth form the old and new
transversal sets agree over every extension.

The new first six columns in edge order are \(x,y,z',u,v',w'\),
where
\[
 z'=-x-y-z,\qquad v'=-x-u-v,\qquad w'=-y-u-w.
\]
They sum to zero. The new last four columns are \(v_1,v_2,v_3,v'_4\).
For the matrix \(\pi'\) in \eqref{eq:pencil} at \(t=-1\), set
\[
       v'_4=\sum_{i=1}^3
          \det(\pi'v_{i+1},\pi'v_{i+2})v_i
          \quad\text{(indices modulo three)}.
\]
It belongs to \(\ker\pi'\). The checks below include nonvanishing.
In the old independent slots, the sum of the four lifts vanishes
already before quotienting, so \(d(U)=1\). In the new slots the
fourth lift has no components on \(12,13,23\). On those slots the
other three lifts have determinant
\[
  D=\det\mat{a-c&b-c&0\\-a-e&0&d_0-e\\0&-b-f&-d_0-f}.
\]
If \(D\ne0\) all four are independent and \(d(U')=0\).

Here are polynomial certificates over \(\F_p[s]\). In each row
the two matrices have identical sets of nonzero maximal minors
and identical sets of zero tests in \eqref{eq:delta} over the
rational function field. The counts are recorded alongside the
input.
\[
\begin{array}{c|c|c|r|r}
p&(a,b,c,d_0,e,f)&D&\text{bases}&\#\{\Delta_i=0\}\\ \hline
2&(1,s,1+s^2,1,s,1+s+s^2)&s+s^3&218&0\\
3&(1,-1,s,-1,s,s)&s-s^3&194&14
\end{array}
\]
For characteristic three let \(\mathcal G_3=\{s,s+1,s-1,s^2+1\}\).
For characteristic two use
\[
\begin{split}
\mathcal G_2=\{&s,\ s+1,\ s^2+s+1,\ s^3+s^2+1,\ s^3+s+1,\\
 &s^4+s^3+1,\ s^4+s^3+s^2+s+1,\ s^5+s^4+s^3+s^2+1,\\
 &s^5+s^3+1,\ s^6+s^3+1,\ s^6+s^4+s^2+s+1\}.
\end{split}
\]
All nonzero polynomials tested stay nonzero whenever
\(G_p=\prod_{g\in\mathcal G_p}g\) is nonzero. For clarity, the entire
verification may be performed as follows.
\begin{enumerate}
\item For each of the \(252\) five-subsets, expand the two determinants
by the first row recursively in \(\F_p[s]\), and compare zero
indicators at the same subset. Store the common base set \(\mathcal B\).
For each star and each of its triples check
\(\max_{J\in\mathcal B}|J\cap S|=3\), where \(S\) is the set under
test. For each union of two stars the maximum is five. These tests
verify the star condition and that the columns give exactly the
pairwise intersections.
\item At each outside vertex \(j\), take its first three incident
columns \(b_1,b_2,b_3\) in the ten-column order and evaluate
\(\omega_j(r,t)=\det[r\ t\ b_1\ b_2\ b_3]\).
Loop over ten triangles and three edges using \eqref{eq:delta}.
Compare zero indicators for the two matrices at the same indices.
\item For each nonzero determinant and test from these steps, and
for \(D\), divide repeatedly by each listed \(g\) as long as the
remainder is zero. In both rows every residual polynomial is a
nonzero constant.
\end{enumerate}
Now \(\deg G_3=5\) and \(\deg G_2=40\).
For \(q=16,32\) the Euclidean algorithm gives
\(\deg\gcd(G_2,s^q-s)=12\) in both cases. Thus a parameter exists
for every \(q=3^a\ge9\) and \(q=2^a\ge16\). A nonzero value in
the base field remains nonzero in every extension, so
Theorem~\ref{thm:compression} applies throughout.

\subsection{The field of order eight}\label{subsec:eight}
Write \(\F_8=\F_2[\theta]/(\theta^3+\theta+1)\) and encode the element
\(i_0+i_1\theta+i_2\theta^2\) by the digit \(i_0+2i_1+4i_2\).
Keep the first four members of Section~\ref{subsec:pencil} and
use the following two matrices for the fifth kernel,
\[
       A=\mat{3&1&4&1&0\\1&2&6&0&1},\qquad
       B=\mat{5&7&4&1&0\\1&4&1&0&1}.
\]
Applying the six-slot test of Section~\ref{subsec:small} directly
to the images of \(x,y,z,u,v,w\) gives
\[
\begin{array}{c|ccc|rr}
 &\min \Rk(\text{three new lines})&\Rk[v_1\ \cdots\ v_4]&d&
    \text{bases}&\#\{\Delta_i=0\}\\ \hline
 A&3&4&0&210&0\\
 B&3&3&1&210&0
\end{array}
\]
All twelve entries on the old stars are nonzero. The two base sets
have intersection of size \(210\), by testing each five-subset with
the same indices.

To compare transversals over all extensions it is useful to project
to their intersection point with \(U_1\). For \(N=A,B\), put
\(p=(a,b,c,0,0)\) and form the \(4\times5\) matrix \(D_N(p)\)
with rows \(\omega_i(p,\cdot)\) for \(i=2,3,4,5\). Use the three
forms from Section~\ref{subsec:char5} and the exterior product of
the rows of \(N\). The vector of maximal minors is
\(f_N(a,b,c)(a,b,c,0,0)\), with coefficient lists for the two cubics
as follows.
\begin{equation}\label{eq:cubics}
\begin{array}{c|rrrrrrrrrr}
 &c^3&bc^2&b^2c&b^3&ac^2&abc&ab^2&a^2c&a^2b&a^3\\ \hline
 f_A&0&7&4&0&1&7&5&6&6&0\\
 f_B&0&4&6&0&5&6&1&4&4&0
\end{array}
\end{equation}
For example one can take the determinant after deleting column one
and divide by \(a\) in \(\F_8[a,b,c]\). The remaining identities
follow since \(D_N(p)p^{\mathsf t}=0\) and the generic rank is four.
There are no signs to keep in characteristic two.

At a projective point the rank never drops below three, even after
extension of the field. Here is a certificate using the \(3\)-minors.
Use rows labelled \(2,3,4,5\) and columns \(1,\ldots,5\).
Take the following row and column selections, in the indicated order,
\[
\begin{array}{c|l}
\text{rows}&\text{columns}\\ \hline
234&124,\ 125,\ 134,\ 135,\ 234,\ 235\\
235&124,\ 125\\
245&134\\
345&234 .
\end{array}
\]
Expand each determinant in the ten monomials of \eqref{eq:cubics}.
The resulting coefficient matrices have determinants \(2\) for \(A\)
and \(6\) for \(B\). Thus these minors span all cubics, which have
no common projective zero.

It follows that each point on \(f_N=0\) gives just one transversal,
the two-dimensional kernel of \(D_N(p)\), and no point off the cubic
gives one. Conversely, a transversal meets \(U_1\) in a unique point,
so this is a bijection on rational points over each extension.
Finally, for row vectors one checks
\[
   T=\mat{1&3&7\\3&7&3\\0&0&5},\qquad
   \det T=1,\qquad f_B((a,b,c)T)=5f_A(a,b,c).
\]
The two cubic point counts, and therefore the two transversal counts,
agree over all extensions. Theorem~\ref{thm:compression} finishes the
proof of Theorem~\ref{thm:flags}.
\hfill\(\square\)

\clearpage
\section*{Reproducibility}
The formulas and loops above specify the finite checks. The three
standalone programs in \texttt{anc/} use Python 3.9 or later with
only its standard library. Run them with assertions enabled. Each
prints JSON for comparison with its entry in \texttt{anc/results.json}.
\begin{itemize}
\item \texttt{finite.py} verifies the small-field table, the binary
completion counts, the minors of the two order-eight configurations
and the polynomial change of variables in Appendix~\ref{subsec:eight}.
\item \texttt{polynomials.py} expands the determinants in
\eqref{eq:minors} and the tests \eqref{eq:delta} over the integers.
It also checks the two replacement constructions over polynomial
rings and the stated greatest common divisor degrees.
\item \texttt{flags.py} enumerates the flags of Remark~\ref{rem:flags5}
by listing the intermediate pairs \(W<Y\) and grouping equal
endpoint records with multiplicity. It computes the edge ranks,
boundary ranks and the dimension in \eqref{eq:readout} directly.
\end{itemize}
The probabilistic estimates of Section~\ref{sec:seven} use no
numerical approximation.

\section*{Use of artificial intelligence}
OpenAI Codex contributed to the mathematical constructions and proof
arguments throughout the paper, including the completion estimates and
the order-eight cubic calculation. It also generated the verification
programs and drafted the manuscript. The finite calculations use exact
arithmetic. The proofs have not been formalized. The author assumes
responsibility for the final manuscript.

\end{document}